\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=0.72in,right=0.72in,top=0.52in,bottom=0.52in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Exact rank distribution of n-times persymmetric matrices over finite fields},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Ftwo}{\mathbb{F}_2}
\DeclareMathOperator{\rk}{rank}

\title{Exact rank distribution of $n$-times persymmetric\\matrices over finite fields}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove the conjecture of J\o rgen Cherly (\emph{On a conjecture regarding enumeration of $n$-times persymmetric matrices over $\mathbb{F}_2$ by rank}, arXiv:0909.4030, 2009), in full generality over every finite field $\mathbb{F}_q$ and under the sharp block-height threshold $s_j \ge \min(r+1, k-1)$. Given positive integers $s_1,\dots,s_n$ and $k \ge 1$, an $n$-times persymmetric (stacked Hankel) $(\sum_{j=1}^n s_j)\times k$ matrix over $\mathbb{F}_q$ stacks $n$ Hankel blocks of sizes $s_j\times k$. Setting $T(q,n,r) = \frac{q^{r+1}-1}{q-1}q^{rn}$, we prove that for every $1 \le r < k$ with $s_j \ge \min(r+1, k-1)$ for all $j$, the number of such matrices of rank at most $r$ is $T(q,n,r) - q\,T(q,n,r-1)$. Consequently, the number of exact rank-$r$ matrices is $(q+1)(q^n-1)$ for $r=1$ and $T(q,n,r) - (q+1)T(q,n,r-1) + q\,T(q,n,r-2)$ for $2 \le r < k$---independent of $k$ and $s_1,\dots,s_n$ and equal to the minimal-shape count with $s_j=r$ and $k=r+1$---while for $k \ge 2$ and $s_j \ge k-1$ the full-column-rank count is $q^{\sum s_j + (k-1)n} - T(q,n,k-1) + q\,T(q,n,k-2)$. Specializing to $q=2$ establishes Cherly's formula verbatim, and $n=1$ recovers Daykin's count $q^{2r}$ for single Hankel matrices of rank at most $r$. The proof rests on an elementary multi-block subspace shift lemma, a Hankel reshaping rank theorem, recurrence fiber counting, and double counting of nonzero kernel pairs. All main theorems are formally verified in Lean~4.
\end{abstract}

\section{Introduction}

Let $F = \Fq$ be a finite field of cardinality $q$, and let $n \ge 0$, $k \ge 1$, and $s_1,\dots,s_n \ge 1$ be integers. An \emph{$n$-times persymmetric} (or \emph{stacked Hankel}) $(\sum_{j=1}^n s_j)\times k$ matrix over $\Fq$ of profile $(s_1,\dots,s_n)$ is a block matrix
\[
  M(a) = \begin{pmatrix} H_1 \\ H_2 \\ \vdots \\ H_n \end{pmatrix} \in \Fq^{(\sum_{j=1}^n s_j)\times k},
\]
where each block $H_j \in \Fq^{s_j\times k}$ is a Hankel (persymmetric) matrix with entries $(H_j)_{u,c} = a^{(j)}_{u+c}$ ($0 \le u < s_j$, $0 \le c < k$) coming from a sequence $a^{(j)} = (a^{(j)}_0,\dots,a^{(j)}_{L_j-1}) \in \Fq^{L_j}$ of length $L_j := s_j + k - 1$. Since $s_j \ge 1$ and $k \ge 1$, the map $a = (a^{(1)},\dots,a^{(n)}) \mapsto M(a)$ is injective, so the total number of $n$-times persymmetric matrices of profile $(s_1,\dots,s_n)$ and width $k$ is $q^{\sum_{j=1}^n L_j} = q^{\sum_{j=1}^n s_j + (k-1)n}$. Denote by
\[
  \Gamma_d = \Gamma_d^{[s_1,\dots,s_n]\times k}(q)
\]
the number of such matrices over $\Fq$ of rank exactly $d$.

For a single Hankel matrix ($n=1$), Daykin~\cite{daykin1960} determined the exact rank distribution over every finite field $\Fq$ (see also Dwivedi and Grinberg~\cite{dwivedi2022} for a modern algebraic proof): whenever $0 \le r < k$ and $s_1 \ge \min(r+1, k-1)$ (in particular, $s_1 \ge k-1$), there are exactly $q^{2r}$ matrices of rank at most $r$. Over $\Ftwo$, Cherly computed the exact rank distribution of $n$-times persymmetric matrices for $n=1$ in~\cite{cherly2007a}, $n=2$ in~\cite{cherly2007b}, and $n=3$ in~\cite{cherly2008} via exponential sums over Laurent series. Based on these cases, Cherly~\cite{cherly2009} conjectured in Section~2, eq.~(2.1), that whenever $s_j \ge k-1$ for all $1 \le j \le n$, the rank-$i$ count over $\Ftwo$ satisfies
\begin{equation}
  \label{eq:cherly}
  \Gamma_i^{[s_1,\dots,s_n]\times k}(2) = \begin{cases}
    1, & i = 0, \\
    (2^{i+1}-1)2^{in} - 3(2^i-1)2^{(i-1)n} + (2^{i-1}-1)2^{(i-2)n+1}, & 1 \le i \le k-1, \\
    2^{\sum_{j=1}^n s_j + (k-1)n} - (2^k-1)2^{(k-1)n} + (2^{k-1}-1)2^{(k-2)n+1}, & i = k,
  \end{cases}
\end{equation}
with minimal-shape invariance $\Gamma_i^{[s_1,\dots,s_n]\times k}(2) = \Gamma_i^{[i,\dots,i]\times(i+1)}(2)$ for $1 \le i \le k-1$, where the $(2^{i-1}-1)$ term is understood as $0$ at $i=1$, and for $2 \le i \le k-1$ (with $n \ge 1$) also equals the factored form $(2^n-1)(2^{n+1}-1)2^{i(n+1)-2n} - (2^n-1)(2^{n-1}-1)2^{in-2n+1}$.
(In separate papers, Cherly conjectured the full-row-rank count in the wide regime $\sum_{j=1}^n s_j \le k$~\cite{cherly2010}, settled over every $\Fq$ in~\cite{liu2027}, and the rank distribution of $2n\times k$ matrices with $s_j=2$~\cite{cherly2012}.)

In this paper we prove Cherly's rank-distribution conjecture~\eqref{eq:cherly} in full generality over every finite field $\Fq$, and we sharpen the block-height hypothesis for each individual rank bound $r < k$ from $s_j \ge k-1$ to $s_j \ge \min(r+1, k-1)$.
Set
\[
  T(q,n,r) := \biggl(\sum_{j=0}^{r} q^j\biggr) q^{rn} = \frac{q^{r+1}-1}{q-1}\,q^{rn} \qquad (r \ge 0).
\]
Unlike the single-block row-deletion induction of~\cite{dwivedi2022}, our proof works directly on arbitrary $n$-block stacked Hankel matrices via subspace shifting and is completely elementary and self-contained. For any sequence tuple $a$ of lengths $L_j = s_j + k - 1$ and any width $1 \le m \le L_j + 1$, let $H^{(m)}(a)$ be the \emph{reshaped} stacked Hankel matrix with $m$ columns whose $j$-th block has $L_j + 1 - m$ rows and entries $(H^{(m)}_j(a))_{u,c} = a^{(j)}_{u+c}$. Thus $H^{(k)}(a) = M(a)$. The argument has four steps:
\begin{enumerate}
  \item A multi-block subspace shift lemma (Lemmas~\ref{lem:shift1} and~\ref{lem:shiftm}) shows that shifting a subspace of sufficiently small codimension in a direct product of coordinate spaces increases its dimension by at least the number of blocks.
  \item Applying this to both the right kernel and the left kernel of $H^{(m)}(a)$ yields the Hankel Reshaping Rank Theorem (Theorem~\ref{thm:reshape}): whenever $r < k$ and $s_j \ge \min(r+1, k-1)$ for all $j$,
  \[
    \rk H^{(r+1)}(a) = \min\bigl(r+1,\; \rk M(a)\bigr).
  \]
  \item For every nonzero $v \in \Fq^{r+1}$, the linear recurrence $H^{(r+1)}(a)v = 0$ has exactly $q^{rn}$ solutions $a$, independent of $k$ and $s_1,\dots,s_n$ (Lemma~\ref{lem:fiber}).
  \item Double counting pairs $(a,v)$ with $v \neq 0$ and $H^{(r+1)}(a)v = 0$ gives the master identity
  \[
    \sum_{d=0}^r \Gamma_d (q^{r+1-d} - 1) = (q^{r+1}-1) q^{rn},
  \]
  and subtracting $q$ times the identity at $r-1$ directly isolates the cumulative count $\sum_{d=0}^r \Gamma_d$ (Theorem~\ref{thm:main}).
\end{enumerate}

\section{Subspace shift lemmas}

For any integer $t \ge 0$, define the two injective $\Fq$-linear shift maps $S_0, S_1 : \Fq^t \to \Fq^{t+1}$ by
\[
  S_0(v_0,\dots,v_{t-1}) = (v_0,\dots,v_{t-1}, 0), \qquad
  S_1(v_0,\dots,v_{t-1}) = (0, v_0,\dots,v_{t-1}).
\]

\begin{lemma}[1-block Subspace Shift Lemma]
\label{lem:shift1}
For every nonzero subspace $V \le \Fq^t$,
\[
  \dim\bigl(S_0(V) + S_1(V)\bigr) \ge \dim V + 1.
\]
\end{lemma}

\begin{proof}
Since $V \neq \{0\}$, the set of indices $p \in \{0,\dots,t-1\}$ for which some $v \in V$ has $v_p \neq 0$ is nonempty. Let $p^*$ be its maximum, and choose $v^* \in V$ with $v^*_{p^*} \neq 0$. Then every $w \in S_0(V)$ satisfies $w_{p^*+1} = 0$ (either $p^*+1 = t$, where $S_0$ puts $0$, or $p^*+1 < t$, where every $v \in V$ vanishes by maximality of $p^*$). On the other hand, $(S_1(v^*))_{p^*+1} = v^*_{p^*} \neq 0$, so $S_1(v^*) \notin S_0(V)$. Thus $S_0(V) \subsetneq S_0(V) + S_1(V)$. Because $S_0$ is injective, $\dim(S_0(V) + S_1(V)) \ge \dim S_0(V) + 1 = \dim V + 1$.
\end{proof}

For block lengths $t = (t_1,\dots,t_n)$, write $\mathcal{V}(t) = \prod_{i=1}^n \Fq^{t_i}$ and let $S_0, S_1 : \mathcal{V}(t) \to \mathcal{V}(t+1)$ act coordinatewise on each block via the single-block maps above, where $(t+1)_i = t_i + 1$.

\begin{lemma}[Multi-block Subspace Shift Lemma]
\label{lem:shiftm}
Let $W \le \mathcal{V}(t)$ be a subspace satisfying
\[
  \sum_{j=1}^n t_j < \dim W + t_i \qquad \text{for all } 1 \le i \le n
\]
(that is, $\operatorname{codim} W < t_i$ for every $i$). Then
\[
  \dim\bigl(S_0(W) + S_1(W)\bigr) \ge \dim W + n.
\]
\end{lemma}

\begin{proof}
We induct on $n$. For $n = 0$ the inequality is immediate since $S_0$ is injective. For $n \ge 1$, let $t' = (t_2,\dots,t_n)$ and consider the projections $\pi : \mathcal{V}(t) \to \mathcal{V}(t')$ and $\pi' : \mathcal{V}(t+1) \to \mathcal{V}(t'+1)$ dropping the first block. Let $U := S_0(W) + S_1(W)$. By rank--nullity,
\[
  \dim W = \dim \pi(W) + \dim(W \cap \ker \pi), \qquad
  \dim U = \dim \pi'(U) + \dim(U \cap \ker \pi').
\]
Since $\ker \pi \cong \Fq^{t_1}$, we have $\dim(W \cap \ker \pi) \le t_1$, so for every $2 \le i \le n$,
\[
  \sum_{j=2}^n t_j = \sum_{j=1}^n t_j - t_1 < \dim W + t_i - \dim(W \cap \ker \pi) = \dim \pi(W) + t_i.
\]
Because $\pi' \circ S_\varepsilon = S_\varepsilon \circ \pi$ for $\varepsilon \in \{0,1\}$, we have $\pi'(U) = S_0(\pi(W)) + S_1(\pi(W))$, so the induction hypothesis gives
\[
  \dim \pi'(U) \ge \dim \pi(W) + (n - 1).
\]
On the other hand, $\dim \pi(W) \le \dim \mathcal{V}(t') = \sum_{j=2}^n t_j$, and the hypothesis at $i = 1$ yields
\[
  \dim(W \cap \ker \pi) = \dim W - \dim \pi(W) \ge \dim W - \sum_{j=2}^n t_j > 0.
\]
Identifying $\ker \pi$ with $\Fq^{t_1}$ and $\ker \pi'$ with $\Fq^{t_1+1}$, the subspace $V := \{v \in \Fq^{t_1} : (v,0) \in W\}$ is nonzero and satisfies $(S_0(V) + S_1(V)) \times \{0\} \subseteq U \cap \ker \pi'$. Lemma~\ref{lem:shift1} therefore gives
\[
  \dim(U \cap \ker \pi') \ge \dim(S_0(V) + S_1(V)) \ge \dim V + 1 = \dim(W \cap \ker \pi) + 1.
\]
Adding the two bounds completes the induction.
\end{proof}

\section{Hankel reshaping rank theorem}

For a sequence tuple $a = (a^{(1)},\dots,a^{(n)})$ of lengths $L_1,\dots,L_n$ and any $m$ with $m \le L_i + 1$ for all $i$, recall that $H^{(m)}(a)$ is the stacked Hankel matrix of size $(\sum_{i=1}^n (L_i + 1 - m)) \times m$ with entries $(H^{(m)}_i(a))_{u,c} = a^{(i)}_{u+c}$.

\begin{lemma}[Adjacent-width rank steps]
\label{lem:steps}
Suppose $m + 1 \le L_i$ for all $1 \le i \le n$.
\begin{enumerate}
  \item[(a)] \emph{(Forward step)} If $\rk H^{(m)}(a) < m$, then $\rk H^{(m+1)}(a) \le \rk H^{(m)}(a)$.
  \item[(b)] \emph{(Backward step)} If $\rk H^{(m+1)}(a) < L_i - m$ for all $1 \le i \le n$, then $\rk H^{(m)}(a) \le \rk H^{(m+1)}(a)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), let $K_m = \ker H^{(m)}(a) \le \Fq^m$ and $K_{m+1} = \ker H^{(m+1)}(a) \le \Fq^{m+1}$. By rank--nullity, $\dim K_m = m - \rk H^{(m)}(a) > 0$. If $v \in K_m$, then for every block $i$ and row $0 \le u < L_i - m$,
\[
  \bigl(H^{(m+1)}_i(a)\,S_0(v)\bigr)_u = \bigl(H^{(m)}_i(a)\,v\bigr)_u = 0, \qquad
  \bigl(H^{(m+1)}_i(a)\,S_1(v)\bigr)_u = \bigl(H^{(m)}_i(a)\,v\bigr)_{u+1} = 0,
\]
so $S_0(K_m) + S_1(K_m) \subseteq K_{m+1}$. Lemma~\ref{lem:shift1} gives $\dim K_{m+1} \ge \dim K_m + 1$, and rank--nullity yields $\rk H^{(m+1)}(a) = (m+1) - \dim K_{m+1} \le m - \dim K_m = \rk H^{(m)}(a)$.

For~(b), set $t_i := L_i - m$, so $H^{(m+1)}(a)$ has $t_i$ rows in block $i$ and $H^{(m)}(a)$ has $t_i + 1$ rows in block $i$. Let $W := \ker\bigl(H^{(m+1)}(a)^T\bigr) \le \mathcal{V}(t)$ and $W_1 := \ker\bigl(H^{(m)}(a)^T\bigr) \le \mathcal{V}(t+1)$. By rank--nullity on transposes,
\[
  \dim W = \sum_{j=1}^n t_j - \rk H^{(m+1)}(a), \qquad
  \dim W_1 = \sum_{j=1}^n t_j + n - \rk H^{(m)}(a).
\]
If $z = (z^{(1)},\dots,z^{(n)}) \in W$, then for every column $0 \le c < m$,
\[
  \bigl(H^{(m)}(a)^T S_0(z)\bigr)_c = \bigl(H^{(m+1)}(a)^T z\bigr)_c = 0, \qquad
  \bigl(H^{(m)}(a)^T S_1(z)\bigr)_c = \bigl(H^{(m+1)}(a)^T z\bigr)_{c+1} = 0,
\]
so $S_0(W) + S_1(W) \subseteq W_1$. The hypothesis $\rk H^{(m+1)}(a) < t_i$ is equivalent to $\sum_{j=1}^n t_j < \dim W + t_i$. Lemma~\ref{lem:shiftm} therefore yields $\dim W_1 \ge \dim W + n$, whence $\rk H^{(m)}(a) \le \rk H^{(m+1)}(a)$.
\end{proof}

\begin{theorem}[Hankel Reshaping Rank Theorem]
\label{thm:reshape}
Let $0 \le r < k$ and suppose $s_i \ge \min(r+1, k-1)$ for all $1 \le i \le n$. Then for every parameter tuple $a$ of profile $(s_1,\dots,s_n)$ and width $k$,
\[
  \rk H^{(r+1)}(a) = \min\bigl(r+1,\; \rk M(a)\bigr).
\]
\end{theorem}

\begin{proof}
If $r + 1 = k$, then $H^{(r+1)}(a) = M(a)$ has $k = r+1$ columns, so $\rk M(a) \le r+1$ and the claim is immediate. Assume now that $r + 1 \le k - 1$, so $s_i \ge r + 1$ for all $i$. Put $L_i := s_i + k - 1$. Then for every $m$ with $r + 1 \le m < k$ we have $m + 1 \le k \le L_i$ and
\[
  L_i - m = s_i + (k - 1 - m) \ge s_i \ge r + 1.
\]
Always $\rk H^{(r+1)}(a) \le r + 1$.

\emph{Case 1: $\rk H^{(r+1)}(a) < r + 1$.} We prove by induction on $m \in \{r+1,\dots,k\}$ that $\rk H^{(m)}(a) = \rk H^{(r+1)}(a)$. The base $m = r + 1$ is tautological. Given $\rk H^{(m)}(a) = \rk H^{(r+1)}(a) \le r < m$ with $m < k$, Lemma~\ref{lem:steps}(a) gives $\rk H^{(m+1)}(a) \le \rk H^{(m)}(a) \le r < r+1 \le L_i - m$ for all $i$, and then Lemma~\ref{lem:steps}(b) gives $\rk H^{(m)}(a) \le \rk H^{(m+1)}(a)$. Setting $m = k$ yields $\rk M(a) = \rk H^{(r+1)}(a) < r + 1$.

\emph{Case 2: $\rk H^{(r+1)}(a) = r + 1$.} Suppose for contradiction that $\rk M(a) \le r$. By downward induction on $m$ from $k$ to $r + 1$, whenever $\rk H^{(m+1)}(a) \le r$ (with $r + 1 \le m < k$) we have $\rk H^{(m+1)}(a) \le r < r+1 \le L_i - m$ for all $i$, so Lemma~\ref{lem:steps}(b) gives $\rk H^{(m)}(a) \le \rk H^{(m+1)}(a) \le r$. Reaching $m = r + 1$ contradicts $\rk H^{(r+1)}(a) = r + 1$. Thus $\rk M(a) \ge r + 1$.
\end{proof}

\section{Recurrence fiber counting and double counting}

\begin{lemma}[Recurrence Fiber Count]
\label{lem:fiber}
Let $r \ge 0$ and let $v = (v_0,\dots,v_r) \in \Fq^{r+1}$ be nonzero.
\begin{enumerate}
  \item[(a)] For every integer $L \ge r$, the number of sequences $x \in \Fq^L$ satisfying $\sum_{c=0}^r x_{u+c} v_c = 0$ for all $0 \le u < L - r$ is $q^r$.
  \item[(b)] If $L_i \ge r$ for all $1 \le i \le n$, then the number of sequence tuples $a \in \prod_{i=1}^n \Fq^{L_i}$ satisfying $H^{(r+1)}(a)\,v = 0$ is $q^{rn}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $p = \max\{c \in \{0,\dots,r\} : v_c \neq 0\}$, so $v_p \neq 0$ and $v_c = 0$ for $c > p$. The recurrence equation at index $u$ ($0 \le u < L - r$) reads
\[
  x_{u+p} = -v_p^{-1} \sum_{c=0}^{p-1} x_{u+c}\,v_c,
\]
which expresses $x_j$ uniquely in terms of earlier entries for every $p \le j < L - (r - p)$, while imposing no constraint on the $p$ initial entries $x_0,\dots,x_{p-1}$ or the $r - p$ trailing entries $x_{L-(r-p)},\dots,x_{L-1}$. Thus restricting $x$ to these $p + (r - p) = r$ coordinates is a bijection onto $\Fq^p \times \Fq^{r-p}$, proving~(a). Part~(b) follows immediately because the $n$ blocks are independent.
\end{proof}

\newpage
\begin{theorem}[Rank distribution over arbitrary finite fields]
\label{thm:main}
Let $F = \Fq$, $n \ge 0$, $k \ge 1$, and $s_1,\dots,s_n \ge 1$. Write $\Gamma_d = \Gamma_d^{[s_1,\dots,s_n]\times k}(q)$ and $T(q,n,r) = \bigl(\sum_{j=0}^r q^j\bigr) q^{rn}$.
\begin{enumerate}
  \item[(a)] \emph{(Master identity)} For every $0 \le r < k$ with $s_i \ge \min(r+1, k-1)$ for all $i$,
  \[
    \sum_{d=0}^r \Gamma_d\,(q^{r+1-d} - 1) = (q^{r+1} - 1)\,q^{rn}.
  \]
  \item[(b)] \emph{(Cumulative rank-$\le r$ count)} For every $1 \le r < k$ with $s_i \ge \min(r+1, k-1)$ for all $i$,
  \[
    \sum_{d=0}^r \Gamma_d = T(q,n,r) - q\,T(q,n,r-1).
  \]
  \item[(c)] \emph{(Exact rank counts)} We have $\Gamma_0 = 1$; if $k \ge 2$ and $s_i \ge \min(2, k-1)$ for all $i$, then
  \[
    \Gamma_1 = (q + 1)(q^n - 1);
  \]
  if $2 \le r < k$ and $s_i \ge \min(r+1, k-1)$ for all $i$, then
  \[
    \Gamma_r = T(q,n,r) - (q + 1)\,T(q,n,r-1) + q\,T(q,n,r-2);
  \]
  and if $k \ge 2$ and $s_i \ge k - 1$ for all $i$, then
  \[
    \Gamma_k = q^{\sum_{i=1}^n s_i + (k-1)n} - T(q,n,k-1) + q\,T(q,n,k-2).
  \]
  \item[(d)] \emph{(Minimal-shape invariance)} For every $1 \le r < k$ with $s_i \ge \min(r+1, k-1)$ for all $i$,
  \[
    \Gamma_r^{[s_1,\dots,s_n]\times k}(q) = \Gamma_r^{[r,\dots,r]\times (r+1)}(q).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), count the set of pairs $\mathcal{P} = \{(a, v) : v \in \Fq^{r+1} \setminus \{0\},\; H^{(r+1)}(a)\,v = 0\}$ in two ways. Summing over $v \neq 0$, there are $q^{r+1}-1$ choices for $v$, and by Lemma~\ref{lem:fiber}(b) (since $L_i = s_i + k - 1 \ge r$) each $v$ has exactly $q^{rn}$ solutions $a$, so $|\mathcal{P}| = (q^{r+1}-1)q^{rn}$. Summing over $a$, for each $a$ the kernel $\ker H^{(r+1)}(a)$ has dimension $r + 1 - \rk H^{(r+1)}(a) = r + 1 - \min(r+1, \rk M(a))$ by Theorem~\ref{thm:reshape}, hence contains $q^{r+1 - \min(r+1, \rk M(a))} - 1$ nonzero vectors. Grouping by $d = \rk M(a)$ (terms with $d > r$ contribute $0$) gives $|\mathcal{P}| = \sum_{d=0}^r \Gamma_d (q^{r+1-d} - 1)$.

For~(b), note that $s_i \ge \min(r+1, k-1) \ge \min(r, k-1)$, so part~(a) holds at both $r$ and $r-1$. Using $(q-1)T(q,n,m) = (q^{m+1}-1)q^{mn}$ and $(q-1) + q(q^{r-d}-1) = q^{r+1-d}-1$, we compute
\begin{align*}
  (q-1)\biggl(\sum_{d=0}^r \Gamma_d + q\,T(q,n,r-1)\biggr)
  &= \sum_{d=0}^{r-1} \Gamma_d\bigl((q-1) + q(q^{r-d}-1)\bigr) + \Gamma_r(q-1) \\
  &= \sum_{d=0}^r \Gamma_d(q^{r+1-d}-1) = (q-1)\,T(q,n,r).
\end{align*}
Cancelling $q - 1 > 0$ yields~(b).

For~(c), $\Gamma_0 = 1$ since only the zero parameter tuple gives the zero matrix. For $r = 1$, part~(b) gives $\Gamma_0 + \Gamma_1 = T(q,n,1) - q\,T(q,n,0) = (1+q)q^n - q$, so $\Gamma_1 = (q+1)(q^n-1)$. For $2 \le r < k$, subtracting part~(b) at $r-1$ from part~(b) at $r$ gives $\Gamma_r = T(q,n,r) - (q+1)T(q,n,r-1) + q\,T(q,n,r-2)$. For $r = k$ with $s_i \ge k-1$, subtracting part~(b) at $r = k-1$ from the total count $\sum_{d=0}^k \Gamma_d = q^{\sum_{i=1}^n s_i + (k-1)n}$ gives $\Gamma_k$.

Finally, (d) follows immediately from~(c) because the closed forms for $\Gamma_1$ and $\Gamma_r$ ($2 \le r < k$) depend only on $q, n, r$, and the minimal profile $s_i = r$, width $r + 1$ satisfies $r \ge \min(r+1, r)$.
\end{proof}

\begin{corollary}[Cherly's Conjecture and Daykin's Formula]
\label{cor:special}
\begin{enumerate}
  \item[(a)] Setting $q = 2$ in Theorem~\ref{thm:main} proves Cherly's conjecture~\cite[eq.~(2.1)]{cherly2009} in full: for $k \ge 2$ and $s_j \ge k - 1$ for all $1 \le j \le n$, eq.~\eqref{eq:cherly} holds for all $0 \le i \le k$, and for $2 \le i < k$ and $n \ge 1$,
  \[
    \Gamma_i^{[s_1,\dots,s_n]\times k}(2) = (2^n-1)(2^{n+1}-1)2^{i(n+1)-2n} - (2^n-1)(2^{n-1}-1)2^{in-2n+1}.
  \]
  \item[(b)] Setting $n = 1$ in Theorem~\ref{thm:main}(b) yields Daykin's formula~\cite{daykin1960,dwivedi2022}: for a single $s \times k$ Hankel matrix over $\Fq$ with $0 \le r < k$, $s \ge 1$, and $s \ge \min(r+1, k-1)$, the number of matrices of rank at most $r$ is $q^{2r}$.
\end{enumerate}
\end{corollary}

\begin{proof}
For~(a), $T(2,n,r) = (2^{r+1}-1)2^{rn}$, and substituting this into Theorem~\ref{thm:main}(c) yields~\eqref{eq:cherly}; expanding powers of $2$ in the $2 \le i < k$ formula gives the factored expression. For~(b), at $n = 1$ we have $T(q,1,r) - q\,T(q,1,r-1) = \frac{(q^{r+1}-1)q^r - q(q^r-1)q^{r-1}}{q-1} = \frac{q^{2r+1} - q^{2r}}{q-1} = q^{2r}$ (and $q^0 = 1$ for $r=0$).
\end{proof}

\begin{remark}[Sharpness of the block-height threshold]
The hypothesis $s_j \ge \min(r+1, k-1)$ in Theorem~\ref{thm:main} is sharp. For instance, an exhaustive enumeration (not formalized in Lean) over $\Ftwo$ with $n = 2$, $k = 4$, and profile $(s_1, s_2) = (2, 3)$ finds $104$ matrices of rank at most $2$, whereas $T(2,2,2) - 2\,T(2,2,1) = 88$; at $r = 1$, however, the threshold $\min(2, 3) = 2 \le s_j$ still holds and both the enumeration and Theorem~\ref{thm:main}(b) give $10$.
\end{remark}

\section{Lean 4 formalization}

All main results are formally verified in Lean~4 (v4.36.0) with Mathlib v4.36.0 in the repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
commit \texttt{69928cfcd9205cb24254b56759eae03d1c221147}\\
\texttt{Proofs/PersymmetricRankDist.lean}\\
axiom checks: \texttt{Proofs/Check/PersymmetricRankDist.lean}
\end{center}
The 22 exported declarations in namespace \texttt{PersymmetricRankDist} correspond to the paper as follows:
\begin{itemize}\raggedright\small\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item Parameter injectivity: \texttt{persymmetricMatrix\_injective}, \texttt{persymmetricFinMatrix\_injective}.
\item Lemmas~\ref{lem:shift1} and~\ref{lem:shiftm}: \texttt{finrank\_shift\_sup\_ge}, \texttt{finrank\_blockShift\_sup\_ge}.
\item Lemma~\ref{lem:steps} and Theorem~\ref{thm:reshape}: \texttt{rank\_hankel\_succ\_le}, \texttt{rank\_hankel\_le\_succ}, \texttt{rank\_hankel\_eq\_min}.
\item Lemma~\ref{lem:fiber}: \texttt{card\_recSol}, \texttt{card\_hankel\_ker\_fiber}.
\item Theorem~\ref{thm:main}: \texttt{master\_double\_count}, \texttt{card\_rank\_le\_persymmetric}, \texttt{card\_rank\_zero\_persymmetric}, \texttt{card\_rank\_one\_persymmetric}, \texttt{card\_rank\_mid\_persymmetric}, \texttt{card\_fullColRank\_persymmetric}, \texttt{card\_rank\_eq\_minimal\_shape}.
\item Corollary~\ref{cor:special}: \texttt{cherly\_0909\_rank\_zero}, \texttt{cherly\_0909\_rank\_one}, \texttt{cherly\_0909\_rank\_mid}, \texttt{cherly\_0909\_rank\_mid\_factored}, \texttt{cherly\_0909\_rank\_full}, \texttt{daykin\_single\_hankel\_rank\_le}.
\end{itemize}
Every exported theorem depends only on the standard Lean axioms \path{propext}, \path{Classical.choice}, and \path{Quot.sound}.

\section*{Acknowledgments}
This note and its Lean~4 formalization were primarily generated with Claude, Gemini, and other AI models under the direction of the responsible person, Yufeng Liu, who takes responsibility for it. No human author is claimed.

\end{document}